\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Selecting three rows from six in a real isometry},
  pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\cof}{\operatorname{cof}}

\newcommand{\T}{\mathcal T}

\newcommand{\topT}{\mathsf T}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\AAa}{\mathrm{A}}
\newcommand{\BBb}{\mathrm{B}}
\newcommand{\CCc}{\mathrm{C}}

\begin{document}
\title[Selecting three rows from six]{Selecting three rows from six\\in a real isometry}
\author{Nazeeh Abdul-Hadi\\ Independent Researcher, Blacksburg, VA, USA\\ \texttt{nazeeh.hadiabdul@gmail.com}\quad ORCID: 0009-0002-8713-2577}
\date{December 12, 2026. Revised December 16, 2026}
\subjclass[2020]{Primary 15A18, 15A60; Secondary 65F35, 65G30}
\keywords{Submatrix selection, smallest singular value, Parseval frame,
Pl\"ucker coordinates, interval arithmetic}
\begin{abstract}
We prove the real $(6,3)$ case of the Goreinov--Tyrtyshnikov--Zamarashkin
conjecture. Every real $6\times3$ matrix with orthonormal columns contains
a square row submatrix with smallest singular value at least $1/\sqrt6$.
There are four equality classes under signed row permutations
and orthogonal changes of basis. Six distinct nonzero row directions
give strict inequality. We derive two alternative linear tests on
the twenty squared maximal minors. An integer interval computation
confines a possible extremizer to three types of regions. Within each
region a rational linear estimate and the signed cofactor identities
force the small minors to vanish. A Lean~4 formalization uses
a second certificate for the finite step.
\end{abstract}
\maketitle

\section{The result}

For a real $6\times3$ matrix $U$ satisfying $U^{\topT}U=I_3$, put
\[
  \T=\{J\subseteq\{1,\ldots,6\}:\abs{J}=3\},\qquad
  m(U)=\max_{J\in\T}\lambda_{\min}(U_J^{\topT}U_J),
\]
where $U_J$ consists of the rows in $J$. We use the following isometry
associated with any real $3\times3$ matrix $X$:
\[
   F(X)=\begin{pmatrix}I_3\\X\end{pmatrix}
                    (I_3+X^{\topT}X)^{-1/2}.
\]
Write $s=\sqrt5/3$, $b=\sqrt{5/8}$, and $c=3\sqrt5/8$.

\begin{theorem}\label{thm:result}
Every such $U$ satisfies $m(U)\ge 1/6$. Equality holds precisely for
the signed row permutations of $F(X)Q$, where $Q$ is orthogonal and
$X\in\{X_{\AAa},X_{\BBb},X_{\BBb}^{\topT},X_{\CCc}\}$ with
\begin{equation}\label{eq:models}
 X_{\AAa}=\begin{pmatrix}s&s&s\\s&s&s\\s&s&s\end{pmatrix},\qquad
 X_{\BBb}=\begin{pmatrix}1&1&1\\0&b&b\\0&b&b\end{pmatrix},\qquad
 X_{\CCc}=\begin{pmatrix}c&c&b\\c&c&b\\b&b&0\end{pmatrix}.
\end{equation}
The classes are distinct. Every nonsingular triple in them is sharp.
\end{theorem}

\begin{corollary}\label{cor:directions}
If the six rows span six distinct lines, some triple $J$ satisfies
$6U_J^{\topT}U_J-I_3\succ0$.
\end{corollary}
\begin{proof}
Each displayed matrix and its transpose have repeated rows.
The normalizing factor on the right is invertible.
\end{proof}

Goreinov, Tyrtyshnikov and Zamarashkin \cite[(2.6)]{gtz}
asked whether every real $n\times k$ isometry admits a square row
submatrix with inverse spectral norm at most $\sqrt n$.
This is equivalent to a least singular value of at least $1/\sqrt n$.
Sengupta and Pautov \cite{sp} proved the two-column case.
Sun \cite{sun} gave a constructive weighted argument.
Orthogonal complementation also gives the codimension-two case.
Thus $(6,3)$ is the first pair with both dimension and
codimension at least three.

Holden \cite[Theorem 7.2]{holden} proved the bound when the nonzero
rows have at most $k+2$ directions, allowing arbitrary multiplicities.
His counterexamples concern a complex extension.
Nesterenko \cite{nest} constructed extremal examples from weighted
series-parallel graphs and proved a uniqueness theorem for the weights
on a fixed graph. Holden \cite[Section 8]{holden} also gave sharp
examples by duplicating simplex rows. Our contribution is the upper
bound on the best inverse norm over \emph{all} real frames in this
dimension and the necessity of the equality list. We make no claim to
priority for the examples themselves.

Here is the structure of the proof. Squaring the maximal minors gives
coordinates in which a necessary test for $m(U)\le1/6$ is a disjunction
of linear inequalities. A maximum-volume triple bounds the coordinates
of a graph representation. The finite calculation in
Section~\ref{sec:cover} reduces this bounded domain to neighborhoods
of the three supports in \eqref{eq:models}. We first explain why the
necessary test is rigid in those neighborhoods. In particular, the
finite calculation does not have to separate a strict inequality
from equality by a numerical tolerance.

\section{A test on twenty minors}\label{sec:test}

Choose a triple of maximum absolute determinant. Its determinant is
nonzero since $U$ has rank three. Permute it to the top and multiply
on the right by the inverse of the top block. This gives
\[
 V=\begin{pmatrix}I_3\\X\end{pmatrix}.
\]
We use $V$ only to record the subspace and ratios of minors. The
isometries $U$ (after the permutation) and $F(X)$ differ by right
orthogonal multiplication, since they have the same column space.

Index the coordinates by $\T$. For the top triple the coordinate
$p_0$ is $1$. Replacing top row $j$ by row $3+i$ gives the coordinate
$x_{ij}$. The ten complementary triples have coordinates $\det X$
and $(\cof X)_{ij}$, respectively, with signed cofactors in their
original positions. These choices of signs give
\begin{equation}\label{eq:coordinates}
 p=(1,X,\det X,\cof X),\qquad q_J=p_J^2=(\det V_J)^2,\qquad
 \abs{p_J}\le1 .
\end{equation}
All maximal minors acquire the same absolute factor under the
change of column basis. This proves the bound in \eqref{eq:coordinates}
and is the only use of maximality.

For $d(J,K)=3-\abs{J\cap K}$ define
\begin{equation}\label{eq:test}
 a_J=\sum_{d(J,K)=1}q_K,\quad
 b_J=\sum_{d(J,K)=2}q_K,\quad
 D_J=125q_J-25a_J+5b_J-q_{J^c}.
\end{equation}
Each sum has nine terms. In particular $D=Mq$ with the symmetric matrix
\begin{equation}\label{eq:matrix}
 M_{JK}=(-1)^{d(J,K)}5^{3-d(J,K)}.
\end{equation}

\begin{lemma}\label{lem:necessary}
If $m(U)\le1/6$, every $J$ satisfies
\begin{equation}\label{eq:alternative}
  D_J\le0\qquad\text{or}\qquad
  (10q_J\le a_J\ \text{and}\ 25q_J\le b_J).
\end{equation}
In particular, $\abs{p_J}>3/5$ implies $D_J\le0$.
Conversely, for any frame, $\abs{p_J}>3/5$ and $D_J=0$
imply $\lambda_{\min}(U_J^{\topT}U_J)=1/6$.
\end{lemma}

\begin{proof}
If $q_J=0$ the second alternative holds. Otherwise put
$C=V_{J^c}V_J^{-1}=U_{J^c}U_J^{-1}$ and denote the eigenvalues of
$C^{\topT}C$ by $\mu_1\ge\mu_2\ge\mu_3\ge0$. Since
\[
 U_J^{\topT}(I_3+C^{\topT}C)U_J=I_3,
 \qquad \lambda_{\min}(U_J^{\topT}U_J)=\frac1{1+\mu_1},
\]
the hypothesis gives $\mu_1\ge5$. Cauchy--Binet, with row weights $t$
on $J$ and $-1$ elsewhere, gives
\begin{align*}
 q_J\prod_{\nu=1}^3(t-\mu_\nu)
  &=\det(tV_J^{\topT}V_J-V_{J^c}^{\topT}V_{J^c})\\
  &=t^3q_J-t^2a_J+tb_J-q_{J^c}.
\end{align*}
If $\mu_2\le5$, evaluation at $5$ gives $D_J\le0$.
If $\mu_2\ge5$, comparison of coefficients gives
$a_J/q_J\ge10$ and $b_J/q_J\ge25$.
When $\abs{p_J}>3/5$ we have $b_J\le9<25q_J$, so $\mu_2<5$.
In this case $D_J=0$ forces $\mu_1=5$.
\end{proof}

The second alternative matters. For $X_{\AAa}$, the bottom triple
has $q_J=0$ and $D_J=24$. Rejecting all positive values of $D_J$
would discard an equality case.

\begin{lemma}\label{lem:order}
Under the hypothesis $m(U)\le1/6$ one may arrange that
\begin{equation}\label{eq:order}
 \begin{gathered}
 x_{11}=\max_{i,j}\abs{x_{ij}}\ \ge\ 74/100,\\
 x_{11}\ge x_{12}\ge x_{13}\ge0,\qquad
 x_{12}\ge x_{21}\ge x_{31}\ge0 .
 \end{gathered}
\end{equation}
The operations used are signed permutations of the rows and columns
of $X$, and possibly transposition.
\end{lemma}
\begin{proof}
For the top triple, $C=X$, hence $\sum x_{ij}^2\ge5$. Move a largest
entry in modulus to $(1,1)$, make its row and column nonnegative by
sign changes, and sort their two remaining entries in decreasing
order. Transpose if necessary. The lower bound follows from
$\sqrt5/3>74/100$.

Signed permutations of the rows and columns of $X$ correspond to
signed permutations within the two row blocks and a change of column
basis of $V$. Transposition permutes the labels of both entries and
cofactors by $(i,j)\mapsto(j,i)$. This preserves complements and
distance: distinct entry labels are at distance one exactly when they
share a row or a column, and $d(J,K^c)=3-d(J,K)$.
Thus \eqref{eq:alternative} is unchanged. Equivalently the graph of
$-X^{\topT}$, with row blocks interchanged, is the orthogonal
complement of the graph of $X$.
\end{proof}

\section{Rigidity near the equality supports}\label{sec:rigidity}

For each model $Y$ in \eqref{eq:models}, let $r$ be its vector of
squared coordinates \eqref{eq:coordinates}, let $F$ be the support
of $r$, and put $G=\T\setminus F$. A region of that type is specified
by
\begin{equation}\label{eq:region}
 \abs{p_i}>3/5\quad(i\in F),\qquad
 \abs{p_i}\le1/400\quad(i\in G).
\end{equation}
A single subscript on $p$ or $q$ labels a triple.
Allow all row and column permutations of the model and its transpose.
Call the coordinates in $F$ active and those in $G$ small. The region imposes no signs.

For clarity put $u=5/8$ and $v=45/64$. The coordinate $r_0$ is $1$
and the determinant coordinate is $0$ in every case. The squared
entry and squared cofactor blocks are as follows:
\begin{equation}\label{eq:r}
\begin{array}{c@{\qquad}c@{\qquad}c}
 &\text{entries}&\text{cofactors}\\[5pt]
 \AAa &\frac59\mathbf1\mathbf1^{\topT}&0\\[10pt]
 \BBb &\begin{pmatrix}1&1&1\\0&u&u\\0&u&u\end{pmatrix}&
       \begin{pmatrix}0&0&0\\0&u&u\\0&u&u\end{pmatrix}\\[14pt]
 \CCc &\begin{pmatrix}v&v&u\\v&v&u\\u&u&0\end{pmatrix}&
       \begin{pmatrix}u^2&u^2&0\\u^2&u^2&0\\0&0&0\end{pmatrix}
\end{array}
\end{equation}
In particular $r_i>9/25$ on $F$.

\begin{lemma}\label{lem:linear}
For each of the three supports, $(Mr)_i=0$ on $F$.
Suppose $q_0=1$, $(Mq)_i\le0$ on $F$ and $0\le q_j\le t^2$ on $G$.
Then
\begin{equation}\label{eq:linear}
 \abs{q_i-r_i}\le 11t^2\qquad(i\in F).
\end{equation}
\end{lemma}
\begin{proof}
We give the rational calculation. Write $F'=F\setminus\{0\}$.
Direct substitution of \eqref{eq:r} into \eqref{eq:matrix} gives
$(Mr)_F=0$. For each $i\in F'$ and each $\epsilon\in\{1,-1\}$ set
\[
 y_{F'}=\epsilon (M_{F'F'})^{-1} e_i,\qquad y_0=0,\quad y_G=0,\qquad
 w=y-r\min_{j\in F}\frac{y_j}{r_j}.
\]
The elimination below checks that these inverses exist. Then $w\ge0$ is supported on $F$,
and $z=Mw$ has $z_{F'}=\epsilon e_i$. Symmetry gives
$r^{\topT}z=0$, so $z_0=-\epsilon r_i$. Consequently
\[
 0\ge w^{\topT}Mq=z^{\topT}q
  =\epsilon(q_i-r_i)+\sum_{j\in G}z_jq_j,\qquad
 \epsilon(q_i-r_i)\le t^2\sum_{j\in G}\max(0,-z_j).
\]
The table gives the maxima of the last sum over $i\in F'$.
\begin{center}
\begin{tabular}{cccc}
\toprule
Type & $\abs F$ & $\epsilon=1$ & $\epsilon=-1$\\
\midrule
$\AAa$ & 10 & $9/5$ & $23/5$\\
$\BBb$ & 12 & $112/25$ & $893/120$\\
$\CCc$ & 13 & $179/64$ & $49099/4800$\\
\bottomrule
\end{tabular}
\end{center}
For reproduction, augment $M_{F'F'}$ by the identity, in the order
\eqref{eq:coordinates} with both blocks read by rows. At each diagonal
position divide the pivot row by its nonzero pivot, then subtract its
multiples from all other rows to clear that column. Use each column
of the right block with both signs in the formula for $w$.
The accompanying \texttt{local.py} performs these steps with fractions
and directly verifies the signs, support and every prescribed
coordinate of $Mw$. The largest entry in the table is below $11$.
\end{proof}

\begin{proposition}\label{prop:rigid}
Suppose \eqref{eq:coordinates} and \eqref{eq:alternative} hold and
$p$ belongs to one of the regions \eqref{eq:region}. Then $X$ is the
corresponding model up to signed row and column permutations and
transposition.
\end{proposition}

\begin{proof}
Undo the permutations and transposition in the region definition.
Set $t=\max_{j\in G}\abs{p_j}$ and $E=10t^2$. Since
$b_i\le9<25q_i$ on $F$, the first alternative holds there.
Lemma~\ref{lem:linear} yields
\begin{equation}\label{eq:magnitude}
 \big|\abs{p_i}-\sqrt{r_i}\big|
   =\frac{\abs{q_i-r_i}}{\abs{p_i}+\sqrt{r_i}}
   \le E\qquad (i\in F).
\end{equation}
All magnitudes are at most one, so a product of two active magnitudes
differs from its model product by at most $2E$.

First consider a small cofactor all four of whose entries are active.
The model products have equal magnitude. In the actual cofactor their
magnitudes must subtract, since a sum would exceed $18/25>t$.
Thus the cofactor has magnitude at most $4E$. This step uses the
real field.

In type $\AAa$ this treats all cofactors.
In type $\BBb$ the two small entries are $x_{21},x_{31}$.
For $i=2,3$, the minor
$x_{11}x_{i2}-x_{12}x_{i1}$ is active. The first product and the
minor both have model magnitude $b$. Since $\abs{x_{12}x_{i1}}\le t$
and $\abs{x_{11}x_{i2}}>9/25$, subtraction cannot change the sign of
the first product. It follows that
\[
 \abs{x_{12}x_{i1}}
 =\big|\abs{x_{11}x_{i2}}-\abs{x_{11}x_{i2}-x_{12}x_{i1}}\big|
 \le 3E .
\]
Hence $\abs{x_{i1}}\le5E$. Each small cofactor containing a small
entry uses both small entries, one per product, and is bounded by
$10E$. The other small cofactors were treated above.
In type $\CCc$, apply the same argument to
$x_{13}x_{31}-x_{11}x_{33}$, whose model magnitude is $b^2$.
It gives $\abs{x_{33}}\le5E$. All small cofactors use only active
entries.

In every case there is a row of three small cofactors. Expansion
along it gives $\abs{\det X}\le30E$. We have thus bounded every
small coordinate, including the determinant:
\[
  t\le30E=300t^2,\qquad 0\le t\le1/400 .
\]
Therefore $t=0$ and $q=r$.

It remains to align the signs. In type $\AAa$ the matrix has rank
one, so row and column signs suffice. In type $\BBb$ make the first
row positive. The zero minors on columns $2,3$ involving the first
row force the two nonzero entries in each remaining row to have the
same sign. In type $\CCc$ make the first row and column positive.
The zero minors on rows $1,2$ force those rows to agree, and the
zero minor on rows $1,3$ and columns $1,2$ gives $x_{32}=x_{31}$.
This proves the assertion.
\end{proof}

\section{The finite cover}\label{sec:cover}

\begin{proposition}[Computer-assisted]\label{prop:cover}
Let $X\in\R^{3\times3}$ satisfy \eqref{eq:order} and suppose that
$p,q$ in \eqref{eq:coordinates} satisfy the bounds there and
\eqref{eq:alternative} for every triple. Then $p$ belongs to one of
the regions \eqref{eq:region}, including their permitted images.
\end{proposition}

\begin{proof}
We describe the exhaustive verification in \texttt{cover.cpp}.
Each node stores closed intervals $P_i$ for all twenty signed
coordinates. Initially $P_0=[1,1]$, $P_1=[74/100,1]$, the other
entries of the first row and column have interval $[0,1]$, and all
remaining intervals are $[-1,1]$. Here $1,\dots,9$ label $X$ by
rows, $10$ labels $\det X$ and $11,\dots,19$ label $\cof X$ by rows.
We show that the following operations retain every point satisfying
the hypotheses within the current box.

\subsection*{Order and minors}
For $x\ge y$ raise the lower endpoint of $x$ to at least the lower
endpoint of $y$ and reduce the upper endpoint of $y$ to at most the
upper endpoint of $x$. Apply this rule in order to
$(x_{12},x_{13})$, $(x_{21},x_{31})$, $(x_{12},x_{21})$ and
$(x_{11},x_{12})$. For the remaining four entries use
$x_{11}\ge\abs{x_{ij}}$, bounding the entry from both sides and
bounding $x_{11}$ below by the minimum possible magnitude.

For a product of intervals take the extreme values among the four
endpoint products. Intersect each cofactor interval with the
difference of the two product intervals in its signed formula.
Explicitly, if $(i,a,b)$ and $(j,c,d)$ are cyclic orders of
$(1,2,3)$, the cofactor is $x_{ac}x_{bd}-x_{ad}x_{bc}$.
Intersect the determinant interval with the three row expansions
$\sum_j x_{ij}(\cof X)_{ij}$. An empty intersection excludes the box.

\subsection*{The linear alternatives}
Let $[\ell_i,h_i]$ be the range of $p_i^2$ on $P_i$.
Process $i=0,\ldots,19$ in order, using the latest bounds.
Let $A$ be the sum of the upper bounds at distance one from $i$,
and $B,H$ the sums of the lower and upper bounds at distance two.
Set
\[
 u=25A-5B+h_{i^c},\qquad
 v=\min(5A,2H).
\]
The first alternative in \eqref{eq:alternative} implies
$125q_i\le u$ and the second implies $50q_i\le v$.
Hence one may decrease $h_i$ to the smaller of its current value
and $\max(0,u/125,v/50)$.

If $50\ell_i>v$, the first alternative is compulsory.
In this case $\delta=u-125\ell_i$ is nonnegative at any feasible
point, since it is a sum of nonnegative quantities:
\begin{align*}
 \delta={}&-D_i+125(q_i-\ell_i)+(h_{i^c}-q_{i^c})\\
 &+25\sum_{d(i,j)=1}(h_j-q_j)+5\sum_{d(i,j)=2}(q_j-\ell_j).
\end{align*}
A negative $\delta$ excludes the box. Otherwise intersect with
\[
 q_j\ge h_j-\delta/25\quad(d(i,j)=1),\qquad
 q_j\le \ell_j+\delta/5\quad(d(i,j)=2).
\]
All these restrictions are necessary, including at equality.

\subsection*{Arithmetic}
Endpoint arithmetic uses signed 64-bit integers. Endpoints have denominator
$N=10^6$ for $p$ and $N^2$ for $q$. A product of two signed coordinates
is formed at scale $N^2$. After a difference or a row expansion we
divide by $N$, rounding the lower endpoint down and the upper endpoint
up. The quotients $u/125$, $v/50$, $\delta/25$ and $\delta/5$ in
the updates are rounded up in units of $1/N^2$ (replace negative
$u$ by zero in the upper bound).

To return from the squared intervals to $P_i$, take the integer
floor of the square root of the lower numerator and the integer
ceiling for the upper one, say $l,h$. Keep the hull of the
intersection with
\[
 [-h/N,-l/N]\ \cup\ [l/N,h/N].
\]
In particular no choice of sign is made across a possible zero.
Integer square roots are obtained by bisection.
Each nonempty stored signed interval remains in $[-1,1]$.
Each squared endpoint remains between $0$ and $N^2$ in numerator
units, even if the lower endpoint overtakes the upper one.
The lifting operation still preserves every feasible point in this
case, since no such point can satisfy both bounds. Before division the determinant expansions are bounded
by $3N^2$, the sums by $9N^2$ each, and the linear calculations
by $400N^2+125$. All are below $2^{63}$. There is no rounding of
the real input to grid points.

\subsection*{Subdivision and outcome}
A pass consists of the order and minor intersections, the squared
interval updates and the return to signed coordinates. Each node
uses at most five passes, stopping early if the last return leaves
the signed intervals unchanged. The test for \eqref{eq:region}
requires each interval to lie entirely in the indicated range.
There are $1+18+9$ possible supports. Type $\BBb$ chooses a row
and a column and has two orientations, while type $\CCc$ chooses
one missing entry.

If a surviving box has not passed the region test, bisect the entry
interval $P_i$ maximizing
\[
  8\,\operatorname{width}(P_i^2)+5\,\operatorname{width}(P_i),
\]
using the first entry in a tie. For endpoints $l/N,h/N$ use
$m/N$ with $m$ the truncation of $(l+h)/2$ toward zero. Use $m=0$
instead when $l<-N/10$, $h>N/10$, and $\abs{m}<N/5$.
Both children contain the split point.
\par\smallskip
\noindent\begin{minipage}{\linewidth}
\begin{tabbing}
\hspace{1em}\=\hspace{1.2em}\=\hspace{1em}\=\kill
\textsc{Visit}$(P)$\\
\>Tighten $P$ by the passes above.\\
\>If excluded, record an exclusion and return.\\
\>If contained in a listed region, record its type and return.\\
\>Choose $i,m$ as above and form $P^-,P^+$ by intersecting\\
\>\> $P_i$ with $(-\infty,m/N]$ and $[m/N,\infty)$, respectively.\\
\>\textsc{Visit}$(P^-)$ and \textsc{Visit}$(P^+)$.
\end{tabbing}
\end{minipage}
\par\smallskip
The executable stops with failure if an unresolved box reaches
depth $120$, if the selected width is below $2/N$, or if the total
would exceed $10^7$ nodes. None of these stops occurred.
Starting at depth zero, the complete execution gave
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
Nodes & Maximum depth & Excluded & $\AAa$ & $\BBb$ & $\CCc$\\
\midrule
$4\,908\,373$ & $97$ & $2\,453\,211$ & $4$ & $522$ & $450$\\
\bottomrule
\end{tabular}
\end{center}
The last four columns sum to $2\,454\,187$ leaves. Each internal node
has two children. Since the root contains the whole domain, the
containment checks and the exhaustive subdivision prove the claim.
\end{proof}

\section{Conclusion}

\begin{proof}[Proof of Theorem~\ref{thm:result}]
Suppose $m(U)\le1/6$. Lemmas~\ref{lem:necessary} and~\ref{lem:order}
give a matrix to which Proposition~\ref{prop:cover} applies.
Proposition~\ref{prop:rigid} identifies that matrix, including its
signs. Undoing the operations gives the asserted list.

Conversely, each model in \eqref{eq:models} has the squared
coordinates in \eqref{eq:r}. On its support, $D_i=0$ by
Lemma~\ref{lem:linear} and $q_i>9/25$. Lemma~\ref{lem:necessary}
gives least squared singular value $1/6$ at each such triple. Off
the support the submatrix is singular. The same argument holds for
the transposes by the distance symmetry in Lemma~\ref{lem:order}.
Thus every frame on the list has $m(U)=1/6$, ruling out $m(U)<1/6$.

Finally, both the number of nonsingular triples and the number of
distinct row directions are invariant under the stated equivalence.
The support sizes $10$, $12$ and $13$ separate the three types.
In the graph of $X_{\BBb}$ the last two rows agree, giving five
directions. In the graph of $X_{\BBb}^{\topT}$ the first bottom
row also repeats the first top row, giving four. This distinguishes
the two orientations and completes the classification.
\end{proof}

\subsection*{Reproduction and scope}
To repeat the finite steps of the interval proof,
run the following commands in the ancillary directory \texttt{anc}.
\begin{verbatim}
python3 local.py
c++ -std=c++17 -O3 cover.cpp -o cover
./cover
\end{verbatim}
The first program needs only the Python standard library. The second
uses no floating-point operations or external libraries. The proof
is computer-assisted. The enumeration concerns real matrices of this
size only.

\subsection*{A second certificate for the finite step}
The \href{https://github.com/nazeeh111/open-mathematics/tree/1cee36373faf4c71544a213569a6e1430108f8c4/problems/31-real-gtz/lean}{Lean 4 project}
uses the same twenty signed minors but a different partition for
Proposition~\ref{prop:cover}. Here we describe the inequalities that
allow an independent check of the partition.

Suppose a point lies outside all the regions. Whenever the first
alternative of \eqref{eq:alternative} has been established throughout
a support $F$, we may impose
\begin{equation}\label{eq:escape}
 160000\sum_{j\notin F}q_j\ \ge\ 1 .
\end{equation}
Indeed, if this fails then all the inactive magnitudes are at most
$1/400$. After undoing the symmetry, Lemma~\ref{lem:linear} gives
$q_i\ge 25/64-11/160000>9/25$ for every active label. This places
the point in the prohibited region. The estimate applies even if
the signs of all the small coordinates are unknown.

Keep both $p_i$ and $q_i$ in linear inequalities. For $l\le x\le h$
use the secant and any tangent
\[
 x^2\le(l+h)x-lh,\qquad x^2\ge 2tx-t^2 .
\]
For $a\le y\le b$, the two lower bounds for $xy$ are
$ly+ax-la$ and $hy+bx-hb$. The two upper bounds are
$ly+bx-lb$ and $hy+ax-ha$. These follow by multiplying
nonnegative endpoint differences. Substituting them in the cofactor
identities and determinant expansions gives linear inequalities in
the same variables. Before choosing an alternative at $i$, one may
already use $125q_i\le25a_i+q_{i^c}$, which follows from either one.

Branch either on a signed coordinate threshold or on the sign of
$D_i$. In the latter case the first child assumes $D_i\le0$.
The other child may impose all three inequalities
\[
 D_i\ge0,\qquad 10q_i\le a_i,\qquad 25q_i\le b_i.
\]
Indeed, the last two must hold if $D_i>0$. Every point with
$D_i=0$ remains in the first child. This extra sign constraint
avoids repeatedly treating a negative score as a second alternative.
An endpoint can also be tightened by giving a nonnegative integer
combination of available inequalities equal to a positive multiple
of the proposed inequality after clearing denominators. At a leaf
the combination instead yields $-1\ge0$. Every proposed identity is
an identity of linear forms in $1$, the nineteen other signed
coordinates and their squares. A floating-point search can propose
the coefficients because the check uses only integer arithmetic.

\subsection*{Exact arithmetic in the checker}
The checker stores a linear form by evaluating an integer polynomial.
In the order $1,q_1,\ldots,q_{19},p_1,\ldots,p_{19}$, the coefficient
at position $j$ multiplies $z^j$, starting at $j=0$.
Addition, subtraction and scaling act coefficientwise.
The checker evaluates this polynomial
at $2^{112}$, keeping a bound on the absolute value of every
coefficient. An identity is accepted only when the difference
evaluates to zero and this bound is strictly below $2^{112}$.
Reduction modulo $2^{112}$ forces the constant coefficient to
vanish. Division and induction then force every coefficient to
vanish. This gives an exact test even for signed coefficients.

The \href{https://github.com/nazeeh111/open-mathematics/tree/1cee36373faf4c71544a213569a6e1430108f8c4/problems/31-real-gtz/certificate}{archived certificate}
uses endpoints in units of $2^{-20}$. It contains $117$ branches on
scores and $892$ splits of signed intervals, with $1\,010$ leaves.
The $17\,373$ endpoint bounds and the leaves give $18\,383$ integer
identities. The Lean kernel checks the identities and joins the
subtrees by equality of the starting bounds and the hypotheses.
This verification is independent of the subdivision in Section~4.

\subsection*{The extremal value}
To connect with the original optimization problem, the formalization takes the minimum of $\|U_Jx\|^2$ over the unit sphere.
Compactness gives a minimizer $v$. If $H=U_J^{\topT}U_J$ and the
minimum is $r$, then $(y+tv)^{\topT}(H-rI)(y+tv)\ge0$ for every
$y$ and every real $t$. The coefficient of $t^2$ is zero, so the
linear coefficient must vanish. Taking $y=(H-rI)v$ gives $Hv=rv$.
Every real eigenvalue is at least $r$ by normalization of an
eigenvector. Taking the maximum over injections of three row labels
therefore gives the same $m(U)$ as in Section~1.

The formal statements cover Theorem~\ref{thm:result} and
Corollary~\ref{cor:directions}, including attainment, sharpness and
uniqueness of the equality class. The
\href{https://github.com/nazeeh111/open-mathematics/blob/1cee36373faf4c71544a213569a6e1430108f8c4/problems/31-real-gtz/lean/Audit.lean}{audit file}
checks the statements with explicit row indices and reports their
axiom dependencies. The proof uses only propositional extensionality,
classical choice and quotient soundness.

\end{document}